\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[numbers,square]{natbib}
\usepackage[hidelinks,pdfusetitle]{hyperref}

\title{Categorical Prasad conjecture}
\author{Rui Chen}
\email{chen12011997@gmail.com} 

\hypersetup{
  pdftitle={Categorical Prasad conjecture},
  pdfsubject={Tempered unitary periods and the derived fibre of quadratic base change},
  pdfkeywords={Unitary periods, Prasad's conjecture, quadratic base change, categorical local Langlands correspondence}
}


\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\paper}[3]{\href{https://arxiv.org/pdf/#1\#page=#2}{#3}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\UU}{\mathrm U}
\newcommand{\Bun}{\mathrm{Bun}}
\newcommand{\Coh}{\mathrm{Coh}}
\newcommand{\QCoh}{\mathrm{QCoh}}
\newcommand{\ICoh}{\mathrm{IndCoh}}
\newcommand{\PP}{\mathfrak P}
\newcommand{\cat}{\mathbb L}
\newcommand{\sS}{\mathcal S}
\newcommand{\sL}{\mathcal L}
\newcommand{\sP}{\mathcal P}
\newcommand{\sO}{\mathcal O}
\newcommand{\sN}{\mathcal N}
\newcommand{\sF}{\mathcal F}
\newcommand{\sM}{\mathcal M}
\newcommand{\sE}{\mathcal E}
\newcommand{\kk}{\mathfrak k}
\newcommand{\mm}{\mathfrak m}
\newcommand{\uu}{\mathfrak u}
\newcommand{\pp}{\mathfrak p}
\newcommand{\ssg}{\mathfrak s}
\newcommand{\llg}{\mathfrak l}
\newcommand{\hh}{\mathfrak h}
\newcommand{\DD}{\mathbb D}
\newcommand{\Lten}{\mathbin{\otimes^{\mathbf L}}}
\newcommand{\RHom}{\operatorname{RHom}}
\newcommand{\RG}{\mathrm R\Gamma}
\newcommand{\rsh}{\mathrm R\mathcal Hom}
\newcommand{\Rp}{\mathrm R p}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\res}{\operatorname{Res}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\nrm}{\mathrm{norm}}
\newcommand{\chv}{\mathfrak c}

\begin{document}

\begin{abstract}
We study graded multiplicities for unitary periods of tempered representations
of $\GL_n(E)$, where $E/F$ is a quadratic extension of $p$-adic fields.
Under the categorical hypotheses of Section~\ref{sec:inputs}, we relate
Takaya and Lin's period object to the derived fibre of quadratic base change.
Localization on the Weil--Deligne stack explains why whole discrete-series
blocks enter the formula. The degree-one classes come from directions normal
to the image of base change.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:main}

Let $E/F$ be a quadratic extension of $p$-adic fields of characteristic zero
with involution $c$. Fix $k=\overline{\Q}_\ell\simeq\C$ with $\ell\ne p$.
We normalize absolute values and parabolic induction. Let $\pi$ be an irreducible
tempered representation of $\GL_n(E)$, $n\ge1$. For a Hermitian space
$V$ of dimension $n$ let $H_V=\UU(V)(F)$ and put
\[
 D_V^i=\Ext^i_{H_V}(\pi,k),\qquad m_V=\dim_k D_V^0,\qquad
 P_{\pi,V}(t)=\sum_{i\ge0}\dim_k D_V^i\,t^i .
\]
We use smooth representations without a prescribed central character.
In the sum over $[V]$ we count both isometry classes, even in odd dimension.

View the parameter $\phi$ as a representation of $W_E\times\SL_2(k)$.
Conjugation acts on $W_E$. When $\phi^c\simeq\phi$, write
\begin{equation}\label{eq:decomp}
 \phi=\bigoplus_{\alpha}\sigma_\alpha^{\oplus m_\alpha}
       \oplus\bigoplus_\beta(\tau_\beta\oplus\tau_\beta^c)^{\oplus d_\beta},
 \qquad r=\sum_\alpha m_\alpha,\qquad s=\sum_\beta d_\beta .
\end{equation}
The $\sigma_\alpha$ are distinct fixed irreducibles. Each $\tau_\beta$
represents a distinct orbit of size two. The Deligne factor is part of each
irreducible. Let $Y_E$ be the smooth variety obtained by varying these
blocks by unramified twists, as in Section~\ref{sec:arithmetic}. Set
$N_\phi=T_\phi Y_E/T_\phi(Y_E^c)$.

\begin{theorem}[Conditional comparison]\label{thm:main}
Assume \textup{(R)} and \textup{(A)} of Section~\ref{sec:inputs}.
If $\phi^c\not\simeq\phi$, all $D_V^i$ vanish. Otherwise $\dim N_\phi=s$
and there are identifications of graded vector spaces
\[
 D_V^i\simeq D_V^0\otimes_k\bigwedge\nolimits^i N_\phi,\qquad
 P_{\pi,V}(t)=m_V(1+t)^s .
\]
In particular $\sum_{[V]}P_{\pi,V}(t)=2^r(1+t)^s$.
\end{theorem}

The multiplicities $m_V$ are given by \cite[\paper{2008.05036v2}{35}{Theorem~5.2.2}]{BP}. Theorem~\ref{thm:yoneda} realizes the isomorphism
by Yoneda composition with
anti-invariant self-extensions of $\pi$.

Let $A=\widehat{\sO}_{Y_E,\phi}$ and let $B$ be the semilocal algebra of
lifts in Section~\ref{sec:arithmetic}. With the restriction map
$f\colon\PP_F\to\PP_E$ and the spectral object $\sS_\pi$
of Section~\ref{sec:inputs}, we obtain
\[
 \left(\bigoplus_{[V]}\RHom_{H_V}(\pi,k)\right)^\vee
 \simeq \RHom_{\PP_E}(\DD\sS_\pi,f_*\omega_{\PP_F})
 \simeq B\Lten_A k .
\]
The first isomorphism uses the hypotheses in Section~\ref{sec:inputs}.
For the second, we describe the neutral object on the Weil--Deligne
stack in Section~\ref{sec:neutral} and compute the pairing in
Section~\ref{sec:localization}. Section~\ref{sec:yoneda} describes
the Yoneda action. We discuss quadratic twisting in
Section~\ref{sec:equiv} and two variants of the comparison in
Sections~\ref{sec:zero} and~\ref{sec:kernel}.

\section{Quadratic base change and the period conjecture}

\subsection{The derived fibre of base change}\label{sec:arithmetic}

For $D=E,F$, we give $\Irr(\GL_n(D))$ the algebraic
structure of \cite[\paper{2008.05036v2}{29}{Section~5.1}]{BP}.
In a component $Y_D$ the variables are unramified twists
of essentially square-integrable factors modulo their stabilizers and
permutations. Locally at a multiset, each distinct factor of multiplicity
$m$ contributes the ring
\[
 R_m=k[[z_1,\ldots,z_m]]^{\mathfrak S_m}
       =k[[e_1,\ldots,e_m]],\qquad R_0=k.
\]
Here $e_j$ are elementary symmetric functions. A finite self-twist group
acts freely on the twist torus, hence does not affect the local parameter.
One may use $(1+z)^{v_F(w)}$ for both fields, where $v_F$ is the
Frobenius exponent. Its restriction uses the residue degree times
$v_E$, an \'etale change of coordinate in characteristic zero.

Let $A=\widehat{\sO}_{Y_E,\phi}$, with maximal ideal $\mm$. Let $B$ be the
product of the completed rings at all lifts to the $F$-side, with its
$A$-algebra structure from base change. We allow the relevant components
on the $F$-side to vary. An invariant irreducible extends in two ways.
Indeed an intertwiner for a coset representative can be rescaled so its
square is the prescribed action of the square of that representative,
by Schur's lemma. The two choices differ by the quadratic character
$\eta_{E/F}$. An exchanged pair comes from the unique induced irreducible.
These constructions commute with the Deligne factor. Thus $B=0$
unless $\phi^c\simeq\phi$. In the invariant case the local maps are
\begin{equation}\label{eq:localmaps}
\begin{array}{rcll}
 R_m&\longrightarrow&\displaystyle\prod_{a=0}^m
       (R_a\widehat\otimes R_{m-a})&\text{for a fixed block},\\[4pt]
 R_d\widehat\otimes R_d &\longrightarrow&R_d&\text{for an exchanged pair}.
\end{array}
\end{equation}
The first map multiplies monic polynomials. The second is the diagonal.
Take completed tensor products of the rows over all the orbits. For flatness over the image, see
\cite[\paper{2008.05036v2}{34}{Lemma~5.1.3}]{BP}.

\begin{proposition}\label{prop:coarse}
For invariant $\phi$, put $I=\ker(A\to B)$ and $R=A/I$.
Then $I$ cuts out $Y_E^c$ by a regular sequence of length $s$, and $B$
is finite free of rank $2^r$ over $R$. For every $R$-module direct summand
$B'$ of $B$ one has, functorially,
\begin{equation}\label{eq:tor}
 H^{-i}(B'\Lten_A k)
   \simeq (B'/\mm B')\otimes_k\bigwedge\nolimits^i(I/\mm I).
\end{equation}
\end{proposition}

\begin{proof}
The ring of ordered roots is finite free over $R_m$. Adjoin a first
root of the universal monic polynomial and then a root of each successive
monic quotient. This gives the ordered-root ring with ranks
$m,m-1,\ldots,1$ in succession. Taking invariants under
$\mathfrak S_a\times\mathfrak S_{m-a}$ gives a direct summand, free over
the local base, of rank $\binom ma$ by the distinct-root fibre.
The sum is $2^m$. On the other row the equations
$e_j-e'_j$ are independent coordinates, for $1\le j\le d$.
They give exactly the fixed locus. Resolve $R$ over $A$ by this Koszul
complex and tensor its residue fibre with the free $R$-module $B'$.
The differential vanishes over the residue field, and the generators
in degree $-1$ form $I/\mm I$, giving \eqref{eq:tor}.
\end{proof}

In particular $N_\phi=(I/\mm I)^\vee$. We now explain why this derived fibre occurs in the period.

\subsection{From a period to a spectral pairing}\label{sec:inputs}

Take $H=\UU(V^+)$ quasi-split, $G=\res_{E/F}H_E$ and $X=G/H$.
Write $i$ for the open neutral basic stratum of $\Bun_G$ and
$f\colon\PP_F\to\PP_E$ for restriction on rank $n$ Weil--Deligne stacks
\cite[\paper{2601.02258v1}{34}{Proposition~4.13}]{TL}.
We use Shapiro as in \cite[\paper{2102.13459v4}{331}{Proposition~IX.6.3}]{FS}. In the Galois
dual pair of \cite[\paper{2601.02258v1}{51}{Section~6.4}]{TL} the duality involution cancels the pinned
unitary action. Both are inverse transpose conjugated by a reversing
matrix. If the matrices differ by alternating signs, the residual inner
action is conjugation by a diagonal matrix of square one. Absorbing it
in the coset representative leaves $W_E$ unchanged. The relative group
is split $\GL_n$ and the map is restriction.
In particular the condition on $\phi$ is ordinary conjugation invariance.
The grading of this homogeneous dual space is trivial.

\noindent\textup{(R)} \emph{The relative input.}
Assume the normalized period conjecture \cite[\paper{2601.02258v1}{49}{Conjecture~6.19}]{TL}
for this pair, with the above dual and Whittaker normalization. In the
notation of \cite[\paper{2601.02258v1}{46}{Definition~6.11}]{TL} it reads
\begin{equation}\label{eq:R}
 \cat_\psi(\sP_X^{\nrm})\simeq \sL,\qquad
 \sL=f_*^{\ICoh}\omega_{\PP_F}.
\end{equation}
Here $\sP_X^{\nrm}=(\Bun_H\to\Bun_G)_!k$ since $X$ is unimodular.

\noindent\textup{(A)} \emph{The absolute input.}
Use compatible categorical equivalences for the two Whittaker data.
Assume the neutral restriction $\cat_{\psi^{-1}}i_!$ is the
Bernstein-centre-linear coherent Springer functor of \cite{BCHN} over $E$,
with the Whittaker and derived parabolic normalizations in
Section~\ref{sec:test}. Assume also the duality compatibility on compact objects
\[
 \cat_\psi\DD_{\rm BZ}\simeq\chv^*\DD\cat_{\psi^{-1}},
 \quad \DD=\rsh(-,\omega),
\]
where $\chv$ denotes Chevalley duality. See \cite[\paper{2606.00983v2}{199}{Theorems~5.5.9(i)} and
\paper{2606.00983v2}{218}{7.0.2}]{HM} with their hypotheses, in particular the standing Eisenstein
compatibility in the general linear argument
\cite[\paper{2606.00983v2}{20}{Conjecture~1.6.2} and
\paper{2606.00983v2}{25}{Theorems~1.7.1--1.7.3}]{HM}. We retain these
identifications explicitly as inputs. Section~\ref{sec:kernel}
gives an alternative using further instances of Conjecture 6.19.

Let $\sS_\pi=\cat_{\psi^{-1}}i_!\pi$ and let $C_V$ be the derived
smooth coinvariants of $\pi|_{H_V}$, with $H^{-i}(C_V)^\vee=D_V^i$.
With Haar measures fixed, we obtain
\begin{align}
 \bigoplus_{[V]} C_V
 &\simeq\RG_c(\Bun_G,i_!\pi\otimes\sP_X^{\nrm})\notag\\
 &\simeq\RHom_{\Bun_G}(\DD_{\rm BZ}i_!\pi,\sP_X^{\nrm})
 \simeq\RHom_{\PP_E}(\DD\sS_\pi,\sL).                         \label{eq:bridge}
\end{align}
The first line follows by the projection formula and
\cite[\paper{2601.02258v1}{26}{Corollaries~2.21--2.22} and
\paper{2601.02258v1}{45}{Proposition~6.4}]{TL}.
The inverse image of the neutral stratum is the disjoint union of the
two $[*/H_V]$, since $H^1(F,G)=1$. On a basic classifying stack compact
pushforward computes derived coinvariants after trivializing the Haar
line. Dualizing a projective resolution gives the indicated Ext.
The second line uses \cite[\paper{2102.13459v4}{180}{Theorem~V.5.1}]{FS}.
The irreducible $\pi$ is compact in the smooth derived category by
finite generation and the finite global dimension of its Noetherian
block algebra. Extension by zero preserves compactness since $i^*$
preserves colimits. Chevalley pullback preserves $\sL$ since it commutes with $f$.
By \cite[\paper{2102.13459v4}{113}{Corollary~IV.1.23}]{FS}, the two classes lie in different open
and closed Kottwitz components of $\Bun_H$, indexed by
$\pi_1(H)_\Gamma=\Z/2$. Thus the two projectors act on $\sL$ itself.

\section{The Weil--Deligne stack and the neutral object}\label{sec:neutral}

\subsection{Local coordinates on the parameter stack}\label{sec:chart}

Write each summand of $\phi$ as $\rho\boxtimes S_a$ with $\rho$ an
irreducible unitary Weil representation and $S_a$ the $a$-dimensional
irreducible of $\SL_2$. Put $\nu=|\cdot|_E$. Its semisimple Weil data are
\[
       \rho\nu^x,\qquad x\in J_a=
       \{-(a-1)/2,\ldots,(a-1)/2\},\qquad \text{step }1.
\]
Write $\lambda$ for the sum of all these data, forgetting monodromy.
Use a separate oriented chain for each $\rho$ and each parity of $a$.
Unitarity separates different labels on a real twist line. Let $V_x$
denote the multiplicity space at a vertex, suppressing the chain label.
Use the arrows $x\to x+1$. With all products and sums taken over the
chains put
\[
 K=\prod_x\GL(V_x),\quad \kk=\Lie K,\quad
 W=\bigoplus_x\Hom(V_x,V_{x+1}),
\]
\[
 Z=\{(A_0,N)\in\kk\times W\mid [A_0,N]=0\}.
\]
The subscript in $A_0$ distinguishes the matrix variable from the ring $A$.
The bracket has component $A_{0,x+1}N_x-N_xA_{0,x}$.
Fix compatible monodromy coordinates under restriction.
We take $v_F(\mathrm{Fr}_F)=1$ and $|\mathrm{Fr}_F|_F=q_F^{-1}$.

\begin{lemma}\label{lem:chart}
An \'etale neighbourhood of the entire fibre over $\lambda$ in $\PP_E$
is an open neighbourhood of the nilpotent $A_0$ locus in $[Z/K]$.
Over this chart the $F$-stack is a finite disjoint union of corresponding
charts $[Z'/K']$. A fixed chain splits at each vertex into two colours,
with colour-preserving arrows. Two exchanged chains give a single chain
embedded diagonally. If $\lambda$ is not invariant the inverse image
of the fibre is empty.
\end{lemma}

\begin{proof}
We give the coordinates to include ramified labels and unramified
self-twists. Use a common open inertia kernel $J\subset I_E$, normal in
$W_F$, on the inertial piece and its conjugate. Take a Frobenius power
$b\in W_E$ central modulo $J$ in $W_F/J$, with $v_F(b)=h>0$ for the
Frobenius exponent $v_F$. This is possible since $I_F/J$ is finite.
Write $\beta$ for the distinct eigenvalues of $\lambda(b)$.

For a nearby Weil part $r_0$, separate the eigenvalue clusters of $r_0(b)$
by factoring its characteristic polynomial into coprime monic factors
labelled by $\beta$. On each cluster choose the root
$U=(r_0(b)/\beta)^{1/h}$ which is unipotent on the given fibre.
These choices are \'etale there. The resultant is invertible, and the derivative of the power map is
$D\mapsto\sum_{i=0}^{h-1}U^i D U^{h-1-i}$, invertible at a unipotent
matrix. The latter is a sum of commuting operators with sole eigenvalue
$1$ in each summand. On the fibre the unique unipotent root is also
given by the finite binomial expansion.

After shrinking, the images of the spectra of $U$ under distinct
$h$-th roots of unity are disjoint. The root commutes with every map
intertwining the normalized $h$-th powers between clusters. Indeed the
divided difference of the power map on left and right multiplication
is invertible there. Thus $U$ commutes with the Weil action and with $N$,
which can join only clusters $\beta$ and $|b|_F\beta$.

The action $w\mapsto r_0(w)U^{-v_F(w)}$ is now semisimple locally in
families. Indeed on each cluster $b$ acts by the fixed scalar $\beta$.
After a scalar unramified twist the action factors through the finite
group $W_E/\langle J,b\rangle$. Its isotypic projectors give vector
bundles, with multiplicities locally constant. Fix the type $\lambda$.
Schur's lemma gives $U=1+A_0$ on the multiplicity spaces and gives the
stated arrows for $N$. Conversely these data recover
$r_0(w)=\lambda(w)(1+A_0)^{v_F(w)}$ and the monodromy. The resulting conditions are open in the matrix variables. We discard the other
choices over the original fibre by excluding eigenvalues of $U$ different
from $1$ whose $h$-th powers are ratios of two of the finitely many
$\beta$'s. The resulting chart induces an isomorphism on that fibre
and on its infinitesimal thickenings by \'etaleness.

Every lift kills $J$ and preserves the same clusters and roots, since
$b$ is central modulo $J$. Thus it amounts to a lift of the rigid Weil
part together with its commuting matrix and compatible arrows.
The two extension choices at each fixed vertex can be made consistently
along a chain by twisting one initial extension by $|\cdot|_F^x$.
Only like colours can be joined. On an exchanged pair use induction
and the common multiplicity space. This proves the description of $K'$
and $W'$ and hence of $Z'$. The same construction respects invariant
flags, since the cluster projectors, roots and isotypic decompositions
preserve them.
\end{proof}

\subsection{Support and duality}\label{sec:local}

The number of centred intervals ending at $x\ge0$ in a chain is
$\dim V_x-\dim V_{x+1}$, interpreting a missing space as zero.
Consequently $\lambda^c\simeq\lambda$ is equivalent to
$\phi^c\simeq\phi$ here. By centre linearity $\sS_\pi$ and its coherent
dual are supported over $\lambda$. For noninvariant $\phi$ the last
term in \eqref{eq:bridge} therefore vanishes. Henceforth assume invariance.

A representation of a finite equioriented line is a direct sum of intervals
$[a,b]$ with identity arrows on their support. Take homogeneous Jordan strings for the degree-one operator
on $\bigoplus_x V_x$, using its graded kernel and image filtrations.
Their multiplicities are recovered by differences of ranks of composites.
In particular $W$ has finitely many orbits. Over $K N$ the fibre in $A_0$
has dimension $\dim K_N$, so $\dim Z=\dim K$. The $\dim W$ equations
are a regular sequence in the smooth ambient space. The virtual tangent
determinants of $\kk$ and $W$ cancel with the group and equations.
Thus $\omega_{[Z/K]}\simeq\sO[0]$ equivariantly. The same holds on the
primed charts.

Restriction is affine. In a frame a lift is specified by a single
invertible matrix with the intertwining and square equations. Thus
$\sL$ is in degree zero locally and corresponds to $f_*\sO$ in $\QCoh$.
Use \cite[\paper{1105.4857v7}{22}{Propositions~3.1.1} and
\paper{1105.4857v7}{123}{11.7.5}]{Gai} on a smooth atlas and
smooth base change. Both arguments of the pairing are bounded below.
Flat pullback of the internal Hom commutes with this localization
by a bounded-above finite-rank resolution of its coherent source.
Its cohomology is supported over $\lambda$, hence is a union of sheaves
on thickenings there. The chart calculates its sections unchanged,
since these thickenings agree and the ambient reductive quotients
of affines have exact sections.

\subsection{The test attached to a single segment}\label{sec:test}

We specify the normalizations of (A) used in computing $\sS_\pi$.
On a Bernstein block generated by an inertial supercuspidal label, the
compact projective generator goes to the coherent Springer sheaf,
the derived pushforward from Weil--Deligne stable flags with one letter
per quotient. The Whittaker projective of the block goes to $\sO$.
Normalized induction is pullback from the Levi followed by proper
pushforward along the stack of stable flags, with derived equations
\cite[\paper{2010.02321v7}{43}{Remark~4.4}]{BCHN}.
See \cite[\paper{2010.02321v7}{8}{Theorems~1.12}, \paper{2010.02321v7}{57}{5.15 and 5.17}]{BCHN} and
\cite[\paper{2606.00983v2}{223}{Theorems~7.2.4 and 7.2.6}]{HM}. Either consistent opposite-parabolic
convention works since the tempered factors can be ordered arbitrarily.

\begin{lemma}\label{lem:single}
For the discrete series with parameter $\rho\boxtimes S_a$, the neutral
object in the chart of Section~\ref{sec:chart} is
$\sO_{\{A_0=0\}}$, with all arrows free and the natural equivariance.
\end{lemma}

\begin{proof}
Here the vertices have dimension one and $K$ is a torus. The $a$ Weil
letters are distinct. After flat completion in the central variables the ring is
\[
 T=k[[u,y_1,\dots,y_{a-1}]][x_1,\dots,x_{a-1}]
              /(x_jy_j\mid 1\le j<a).
\]
The variable $u$ is the first diagonal entry of $A_0$, the $y_j$ are
successive differences, and $x_j$ are arrow coordinates.
The torus characters of the $x_j$ are linearly independent.
There is a unique graded flag for each order of the vertices.
Consequently the completed Springer generator is the sum, with possible
repetitions, of
\[
          T_D=T/(x_j\mid j\notin D),\qquad D\subseteq\{1,\ldots,a-1\}.
\]
An arrow is allowed when its target precedes its source. Every subset
occurs since the underlying graph is a line. For an allowed arrow the
only equation is $x_jy_j=0$.

Put $C=T/(u,y_1,\ldots,y_{a-1})$. It belongs to the thick category of
these summands. On one node $T_j=k[y_j,x_j]/(x_jy_j)$ use
\[
 0\longrightarrow T_j/(x_j)\xrightarrow{\ y_j\ }T_j
          \longrightarrow T_j/(y_j)\longrightarrow0 .
\]
Take products, kill the regular parameter $u$, and extend flatly to
the completed centre. The periodic free resolution with alternating
multiplications by $x_j,y_j$ gives
\[
 \RHom_{T,K}(T_D,C)=
 \begin{cases}k[0]&D=\{1,\ldots,a-1\},\\0&\text{otherwise}.\end{cases}
\]
Indeed for a missing arrow the first multiplication by $x_j$ on the
target is injective. The remaining odd cohomology has nonzero multiples
of the opposite coordinate character, with no $x_j$ left. The other
arrows cannot cancel this character. Invariants for the torus are exact.

Thus $C$ gives a one-dimensional simple module for the completed generator
algebra, seen by the summand $T$. This identifies the simple uniquely
at this centre. In fact the corner for $T$ is $T^K=k[[u,y_1,\ldots,y_{a-1}]]$.
For an idempotent $e$, simples seen by $e$ correspond to simples of
the corner, by taking the unique simple quotient of the module induced
from the corner. The discrete series is generic, hence is seen by the
Whittaker summand $T$. It therefore gives $C$.
\end{proof}

\subsection{The test attached to a tempered representation}\label{sec:flags}

We first justify the use of completion in Lemma~\ref{lem:single}.
The generator has no higher self-extensions on either side. This persists
under flat completion by a bounded-above finite-rank resolution and
exact reductive invariants. Hence derived Hom from the completed
generator identifies its thick closure with perfect modules over its
endomorphism algebra. The discrete series belongs to that closure after
completion, by its finite resolution by finitely generated projectives
in its block. Its simple module stays simple, since the centre acts
through the residue field. Distinct letters give the displayed chart over the completed
centre. An isomorphism between these objects supported over the
closed point descends. Indeed the Hom groups commute with flat completion
and are unchanged on that support, as in Section~\ref{sec:local}.
For the unramified segment compare \cite[\paper{2006.03013v2}{61}{Corollary~4.42}]{Hel}.

Order the $b_0=r+2s$ centred intervals of $\phi$ as $J_1,\ldots,J_{b_0}$,
listing repetitions. Let $\mathcal B=K/P$ be the variety of graded flags
with quotient $j$ a line at every vertex of $J_j$ and zero elsewhere.
Write $\pp,\uu$ for endomorphisms preserving and strictly lowering
the flags and $W_p,W_u$ for the analogous arrow spaces.
Put $W_d=W_p/W_u$ over $\mathcal B$.

The parabolic equations in the chart have the same Koszul form.
After fixing the finite inertia type, the remaining equation on its
invariant endomorphisms is
$\Ad(r_0(\mathrm{Fr}_E))N=|\mathrm{Fr}_E|_E N$. On the nonresonant
eigenspaces of the normalized semisimple action this is an invertible
linear system and eliminates those variables. On the resonant spaces
it is $[A_0,N]=0$ up to an invertible linear operator, by the divided
difference for the power $v_F(\mathrm{Fr}_E)$ of $1+A_0$.
All these reductions preserve the flag filtration, and invertible
changes and eliminations preserve the Koszul algebra.

Form the derived incidence space
\begin{equation}\label{eq:inc}
 \widetilde Z=
 \big\{(\mathcal F,A_0,N)\mid A_0\in\uu,\ N\in W_p,\
           [A_0,N]=0\ \text{in } W_u\big\}_{\rm der}
 \xrightarrow{\ p\ } Z .
\end{equation}
Only the last equations need the Koszul convention. In this and the
following formulas on charts we retain $K$-equivariance.

\begin{lemma}\label{lem:inc}
In the chart the two coherent objects in the test are
\begin{equation}\label{eq:flag}
   \sS_\pi\simeq\Rp_*\sO_{\widetilde Z},\qquad
   \DD\sS_\pi\simeq\Rp_*\big(\det(W_d)^\vee[-b_0]\big).
\end{equation}
\end{lemma}

\begin{proof}
Tempered induction of the unitary discrete series is irreducible.
Apply the parabolic comparison in (A) to Lemma~\ref{lem:single}.
Before pullback one has $A_0\in\pp$, $N\in W_p$ and the equations in
$W_p$. The diagonal equations form the Levi complex. Locally over the
flags the parabolic algebra is obtained from it by adjoining polynomial
off-diagonal variables and the Koszul generators for $W_u$.
Derived pullback therefore replaces the diagonal algebra with the
structure sheaf for zero diagonal $A_0$ and free diagonal arrows.
This gives exactly \eqref{eq:inc}. Keeping redundant diagonal equations
would change the answer.

The projection is proper. By coherent duality its dual is the pushforward
of the dualizing complex of $[\widetilde Z/K]$. The trace pairing
identifies $T\mathcal B$ with $\uu^\vee$. Their determinants cancel,
and the equation bundle $W_u$ cancels its part of $W_p$.
The adjoint determinant of $K$ is trivial. If $h_0=\sum_x\dim V_x$, then
$\dim K=2\dim\uu+h_0$ and $\dim W_d=h_0-b_0$.
The virtual dimension is $2\dim\uu+\dim W_d-\dim K=-b_0$,
which gives the stated shift.
\end{proof}

\section{Localization at the open monodromy orbit}\label{sec:localization}

\subsection{Weights on the boundary}\label{sec:weights}

Call $N$ \emph{open} if it belongs to the dense $K$-orbit in $W$.
It is precisely the sum of the centred intervals with the given
dimension vector. Equivalently, the map ${N^{2x}\colon V_{-x}\to V_x}$ is invertible
for each $x>0$ on each chain. These are open conditions, attained by
the centred strings. They force every string to be centred, since
the two sets of strings present at opposite vertices must coincide.

For any $C\in W$ choose an interval decomposition. On the entire string
$[a,b]$ let $\gamma\colon\Gm\to K_C$ have weight $-(a+b)$.
Write $E_C=\coker(\kk\xrightarrow{[\,\cdot,C\,]}W)$ for the normal space
to the orbit. Then
\begin{equation}\label{eq:signs}
 \Lie K_C\ \text{has weights }\ge0,\qquad
 E_C\ \text{has weights }<0.
\end{equation}
Indeed for source $[a,b]$ and target $[c,d]$ on one chain the kernel
of the commutator has dimension one if $c\le a\le d\le b$ and zero
otherwise. A morphism is constant on the overlap, and each end arrow
must respect it. For the cokernel, subtract the number of common
vertices from the number of arrows from source to target and add the
kernel dimension. This gives one precisely if $a<c\le b+1\le d$.
The weight in both tests is $a+b-c-d$. Only equal intervals have a
weight-zero morphism. Thus $K_C$ has Levi the product of general linear
groups on equal strings, with $\gamma$ central in it. Its unipotent
radical has strictly positive Lie weights, since the positive-weight
ideal in the endomorphism algebra is nilpotent.

\begin{lemma}[Boundary weights]\label{lem:positive}
If $C$ is not open, every weight of $\gamma$ on the cohomology of the
derived fibre $L(0,C)^*\DD\sS_\pi$ is strictly positive.
\end{lemma}

\begin{proof}
Use derived base change in \eqref{eq:flag}. The fibre is the cohomology
on $\mathcal B$ of a bounded-above complex $\sF$ with coherent cohomology.
We compute first at a $\gamma$-fixed flag $z$.
The derived stalk there is zero unless $C$ preserves the flag.
For a stable flag, apart from the line $\det(W_d)^\vee$ and the shift,
the generators before cancellation are
\begin{equation}\label{eq:generators}
 \begin{array}{ll}
 -1\ \text{(exterior)}&(\kk/\uu)^\vee\oplus(W/W_p)^\vee,\\
 -2\ \text{(symmetric)}&(W/W_u)^\vee.
 \end{array}
\end{equation}
The differential on degree $-2$ generators is, up to sign, dual to
\[
       L_C\colon\kk/\uu\longrightarrow W/W_u,\qquad A_0\longmapsto[A_0,C].
\]
To verify \eqref{eq:generators}, start with the Koszul algebra of $Z$,
whose degree $-1$ variables $\epsilon$ have differential $[A_0,N]$.
Adjoin variables $\xi,\zeta$ of degree $-1$ for the two linear
constraints $A_0\bmod\uu$, $N\bmod W_p$.
Use equivariant splittings at $z$ and write $A_u$ for the $\uu$-part.
Adjoin generators of degree $-2$ with differential
\[
             \epsilon-[\xi,N]-[A_u,\zeta]\pmod{W_u}.
\]
Here the variables are written as universal vectors with coefficients in
the appropriate dual spaces. The displayed differential squares to zero
because $[A_u,N_p]$ belongs to $W_u$.

Eliminating the paired variables gives the algebra in \eqref{eq:inc}.
Setting $A_0=0$, $N=C$ and $\epsilon=0$ instead gives
\eqref{eq:generators} with the asserted differential.
After cancelling its linear pairs the surviving symmetric generators
are $(\coker L_C)^\vee$. They have positive weights, since
$\coker L_C$ is a quotient of $E_C$.

For a weight space decomposition of $U$ set
$\alpha(U)=\sum_{j>0}j\dim U_j$, $\beta(U)=\alpha(U^\vee)$.
The same cokernel sign gives
$\alpha(\ker L_C)=\alpha(\kk/\uu)-\alpha(W/W_u)$.
The exterior generators and the determinant thus bound every weight
of the derived stalk below by
\begin{align}
 -\wt\det W_d-\alpha(\kk/\uu)-\alpha(W/W_p)+\alpha(W/W_u)
   &=\beta(W_d)-\alpha(T_z\mathcal B).                         \label{eq:bound}
\end{align}
Here $\pp/\uu$ is diagonal with zero weights and
$T_z\mathcal B=\kk/\pp$.

\emph{Strictness.}
Let $w_{jx}$ be the weight on the $j$-th quotient line at $x\in J_j$.
Summing at each vertex, and then along the actual strings of $C$, gives
\begin{equation}\label{eq:centres}
 \sum_j\sum_{x\in J_j} xw_{jx}
  =-\tfrac12\sum_{[a,b]\text{ in }C}(b-a+1)(a+b)^2<0 .
\end{equation}
If $\beta(W_d)=0$, every sequence $w_{jx}$ is nondecreasing in $x$,
since the diagonal arrow has weight $w_{j,x+1}-w_{jx}$. Pairing $x$
and $-x$ in the centred interval $J_j$ gives a nonnegative sum, a
contradiction. Hence $\beta(W_d)\ge1$.

\emph{The flag cohomology correction.}
Filter $\mathcal B$ by the cells $S$ for the limit
$\lim_{t\to\infty}\gamma(t)z$ in a fixed component $D$. These are the
orbits of the parabolic preserving the weight filtration. They are
filtrable by closure order, as follows also from the rank conditions for
relative position. In the opposite-unipotent chart at a fixed flag,
the exponential identifies the chart with $T_z\mathcal B$ equivariantly.
The cell above the corresponding open in $D$ has precisely the
nonpositive tangent coordinates. Indeed a point whose limit is in the
chart belongs to it by invariance. In these linear coordinates a component in a positive
tangent direction must vanish for the limit at infinity to exist,
and the weight-zero coordinates record that limit. The map to $D$
is affine on these charts. The normal directions have positive
weights, of total weight $\alpha(T_z\mathcal B)$.

Work in the open where $S$ is closed, with inclusion $j$ and normal
bundle $L$. Local cohomology along $S$ is filtered, by powers of its
ideal, with terms
\begin{equation}\label{eq:cousin}
 \RG\big(S,Lj^*\sF\otimes\det L\otimes\Sym^q L\big)[-\codim S],
       \qquad q\ge0 .
\end{equation}
This follows by resolving the regular immersion with the Koszul complex
and dualizing the successive conormal powers. More explicitly,
for the ideal $\mathcal J$ of $S$ the quotients
$\mathcal J^q/\mathcal J^{q+1}$ are $j_*\Sym^q L^\vee$.
Apply $\rsh(-,\sF)$ to the finite filtrations of
$\sO/\mathcal J^m$ and pass to the filtered colimit.
Locally the powers are cofinal with the ideals generated by the
powers of individual regular parameters. Their dual Koszul complexes
compute the \v Cech complex with supports, also for the bounded-above
complex here. On $D$ the derived fibres of the integrand have weights at least one
by \eqref{eq:bound} and the determinant of the positive normal space.

This bound passes to \eqref{eq:cousin}. On $D$ the action on the base is
trivial, so it follows by derived Nakayama applied weight by weight.
Over the affine charts of $D$ the additional cell functions are polynomial
variables of positive weight. For such a variable $y$ of weight $h>0$,
the triangle for multiplication by $y$ shows that if the derived quotient
has no cohomology of weight $m<1$, multiplication from weight $m-h$
onto weight $m$ is surjective in every degree. Iteration gives zero,
since each cohomology module is finitely generated, hence bounded below
in weight. Apply this one variable at a time. These local bounds hold on
intersections by localization on the weight-zero base, so they pass to
global sections. Filtered colimits over ideal powers and the finite
filtration by cells preserve the bound. This proves the lemma.
\end{proof}

\subsection{Vanishing of the boundary pairing}\label{sec:boundary}

\begin{proposition}[Localization]\label{prop:local}
In the pairing \eqref{eq:bridge}, restriction to the open monodromy
locus of the chart is an isomorphism, natural in endomorphisms of
$\sL$.
\end{proposition}

\begin{proof}
On a primed chart set $M=Lf^*\DD\sS_\pi$.
By adjunction the pairing is
\[
       \RHom_{[Z'/K']}(M,\sO).
\] The complex $M$ is bounded above with coherent
cohomology. We can work on the full polynomial charts for the vanishing
argument. Formula \eqref{eq:flag} extends there and is supported at
nilpotent $A_0$, since $A_0$ strictly lowers a flag. Its inverse image
is supported at nilpotent $A'_0$. The open chart contains this entire
locus, so restriction changes neither the original pairing nor its
restriction over the open orbit. In particular one may use the extra dilation of
$A'_0$ throughout the argument.

Remove one $K'$-orbit of $W'$ at a time above the complement of the
open orbit, taking an orbit closed in the remaining open.
At a representative $C'$ write $H'=K'_{C'}$,
$\hh'=\Lie H'$, $E'=W'/[\kk',C']$, and $e=\dim E'$.
The cocharacter of \eqref{eq:signs} on each coloured or diagonal
summand maps to the cocharacter for the resulting $C$ in $W$.
Thus $M$ at $(0,C')$ has strictly positive derived-fibre weights.
The weights of $\hh'$ are nonnegative and those of $E'$ negative.

\emph{The target with supports.}
Compute local cohomology first on the smooth arrow space $W'$ and then
pull back to $Z'$ in the derived sense. This commutes with support by
the localization triangle, or by the \v Cech complex of the complement.
As in \eqref{eq:cousin}, the pieces on the orbit have coefficients
$\det E'\otimes\Sym^q E'[-e]$. The derived inverse image over $C'$ imposes
the linear equations $[A'_0,C']=0$. The cohomology of their Koszul algebra is
\[
       H^{-j}=\sO_{\hh'}\otimes\bigwedge\nolimits^j(E')^\vee,\qquad 0\le j\le e.
\]
It is essential here to keep the excess equations.

Pass to the cohomology layers of the finite Koszul complex.
By the projection formula the coefficients on $[\hh'/H']$ become,
apart from shifts,
\[
 \sO_{\hh'}\otimes\det E'\otimes
     \bigwedge\nolimits^j(E')^\vee\otimes\Sym^q E'
   \simeq \sO_{\hh'}\otimes
     \bigwedge\nolimits^{e-j}E'\otimes\Sym^q E'.
\]
Their global sections before taking invariants have nonpositive weights,
since $k[\hh']$ does. This step also covers $e=0$.

\emph{The source.}
Use adjunction to restrict $M$ in the derived sense to $\hh'$.
Its derived fibre at zero has strictly positive weights. The restriction
admits a minimal graded free resolution over $k[\hh']$, using the
dilation of $A'_0$ with the convention that linear functions have
grading one. This grading is independent of $\gamma$. To see the
assertion, take homogeneous $\gamma$-eigenvector generators from the
top cohomology modulo the positive-degree ideal, lift them to cycles,
and resolve the cone successively downwards. Equivalently cancel all
unit entries in a bounded-above graded free resolution. Graded Nakayama
applies degree by degree. The remaining generators are the cohomology
of the derived fibre, so each has strictly positive $\gamma$-weight.
Hom into the displayed coefficients therefore has strictly negative weights.

\emph{Derived invariants.}
The preceding calculation only needs a $\gamma$-equivariant resolution.
The resulting Ext groups carry their natural rational $H'$-actions.
For the unipotent radical $U'$ the rational group cochains use
$k[U']^{\otimes a}$, of nonpositive weights by \eqref{eq:signs} and
the exponential map. Thus the weights stay strictly negative. Taking
invariants for the reductive Levi, containing $\gamma$, kills them.
This proves vanishing for each piece. The passage to the colimit is
valid since the local cohomology approximants are uniformly bounded
below by the range $0\le j\le e$ after the shift $[-e]$.
A bounded-above finite-rank resolution of $M$ therefore uses finitely
many terms per degree. Sections on a quasi-compact open in the affine
chart use a finite affine cover, followed by exact $K'$-invariants.
The support triangles give the proposition. The comparison map was
restriction on the unprimed chart, hence commutes with all endomorphisms
of the target.
\end{proof}

\subsection{The open stack}\label{sec:open}

Let $C_*$ be the centred representation and $S=K_{C_*}$,
$\ssg=\Lie S$. By the interval test in Section~\ref{sec:weights}, distinct
centred strings have no morphisms and there are no first extensions
between centred strings. Thus $S$ is the product of the general linear
groups of the multiplicity spaces. The open quotient is $[\ssg/S]$,
up to the open conditions of Lemma~\ref{lem:chart}, since $A_0$ must
commute with $C_*$. Every primed representation mapping to this orbit
is centred on every colour. The surviving choices are precisely the
splittings of multiplicities of \emph{whole} strings. The primed
open quotients are $[\llg/L]$, with the maps given by block sum on
fixed strings and the diagonal on exchanged ones.

\subsection{The neutral object on the open orbit}\label{sec:springer}

\begin{lemma}\label{lem:nil}
On $[\ssg/S]$ the restriction of $\sS_\pi$ is the structure sheaf
of the nilpotent cone $\sN_{\ssg}$ with its natural equivariance.
It is the derived pullback of the origin of $\ssg/\!/S$.
\end{lemma}

\begin{proof}
Each map $N^{2x}\colon V_{-x}\to V_x$ on an adapted flag is triangular with
matching dimensions on the two sides of every quotient.
Invertibility forces the same property on every quotient.
The diagonal arrows on each interval are therefore isomorphisms.
Over a ring the same assertion follows by multiplying the determinants
of the diagonal blocks. Thus each quotient of the flag is a centred
string tensored with a line bundle. Locally the extensions split,
by the surjectivity of the commutator for two centred strings.
As the Hom spaces between distinct strings vanish, subflags are exactly
flags on their multiplicity spaces. This argument works in families.

There are no further derived equations here. Filter the map
$\uu\to W_u$, $A_0\mapsto[A_0,N]$, by distance from the diagonal.
On each graded pair it is the same surjective commutator, so the
zero scheme is a vector bundle. Fixing $N=C_*$ leaves $A_0$ strictly
lowering each multiplicity flag. Thus \eqref{eq:inc} on the open is a
product of the usual Springer resolutions.

For completeness we compute their structure sheaf pushforwards.
Let $D$ now denote a vector space of dimension $m$, $T=\End(D)$ and
$c_1,\ldots,c_m$ the coefficients of the characteristic polynomial.
Choose a first line $l\subset D$ and put
\[
          U_m=\{(A_0,l)\in T\times\mathbf P(D)\mid A_0 l=0\}.
\]
The projection $q\colon U_m\to T$ has
$\mathrm Rq_*\sO_{U_m}=\sO_{\det=0}$.
Indeed the defining section of $l^\vee\otimes D$ is regular.
Pushing its Koszul complex down uses only $H^0(\sO)$ and
$H^{m-1}(\sO(-m))$, by the cohomology of projective space.
The two surviving free modules have rank one in total degrees $-1,0$.
The differential is homogeneous of degree $m$ and invertible off the
determinant hypersurface. It is a nonzero multiple of the determinant,
by irreducibility.

For a full lowering flag, the remaining flag lies in $D/l$.
The map to the endomorphisms of $D/l$ is a vector bundle projection
locally on $\mathbf P(D)$. Induction on $m$, starting at $m=1$,
shows that the remaining pushforward is the Koszul complex for
$c_1,\ldots,c_{m-1}$ on $U_m$, since the characteristic polynomial
acquires a factor of the variable. The projection formula now gives
the Koszul complex for all $c_i$ on $T$. It has no negative cohomology,
being the pushforward of an ordinary structure sheaf, and yields
the structure sheaf of the scheme-theoretic nilpotent cone in degree zero.
The constructions are equivariant. Finally
$k[T]^{\GL(D)}=k[c_1,\ldots,c_m]$, by restriction to the dense set
of matrices with distinct eigenvalues and symmetric polynomials.
This proves both assertions, and products give the lemma.
\end{proof}

This is where the cohomological shift of \eqref{eq:flag} is
accounted for. On a smooth stack of virtual dimension zero the pairing
with the coherent dual of a perfect object tensors by the object itself.

\subsection{The spectral calculation and the two Hermitian spaces}\label{sec:conclusion}

\begin{proposition}[Spectral calculation]\label{prop:spectral}
For the flag object \eqref{eq:inc} the pairing on the right of
\eqref{eq:bridge} identifies with $B\Lten_A k$. Under this identification
every endomorphism of the period object acts by derived extension of
scalars from an $A$-linear endomorphism of $B$.
\end{proposition}

\begin{proof}
Use Proposition~\ref{prop:local} and Lemma~\ref{lem:nil}. On the open
chart let $\chi\colon[\ssg/S]\to\ssg/\!/S$ be the characteristic-polynomial
map and let $\sM$ be the restriction of $f_*\sO$.
We may localize on the base at the origin throughout. The smooth
open has trivial dualizing complex, so
\begin{align}
 \RHom(\DD\sS_\pi,\sL)
 &\simeq\RG\big([\ssg/S],\sM\otimes^{\mathbf L}L\chi^* k\big)\notag\\
 &\simeq (\mathrm R\chi_*\sM)\Lten_{\sO_{\ssg/\!/S}} k .        \label{eq:invariants}
\end{align}
In the second line we take the fibre at the origin. The formula
follows term by term using the finite free Koszul resolution of $k$.
On both sides of the open restriction map the groups are reductive
in characteristic zero, so invariants on the affine charts are exact.
Before completion the module in parentheses is consequently the product
of the rings $k[\llg]^L$ localized above the origin, by the description
in Section~\ref{sec:open}. For a block sum the characteristic polynomials
multiply. For a diagonal they agree. Thus its completion is exactly
the $A$-module $B$ of \eqref{eq:localmaps}. Localizing or completing
does not alter the derived residue fibre. All maps in \eqref{eq:invariants}
are natural in $\sM$, and the direct image before taking the fibre
lies in degree zero. This proves the assertion on endomorphisms.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply (R) and (A) in \eqref{eq:bridge}. In the invariant case transport
the two Kottwitz projectors to the module of Proposition~\ref{prop:spectral}.
Write $B_V$ for their images. They are $R$-linear summands of a free
module over the local ring $R$, so they are free. The comparison gives
\begin{equation}\label{eq:individual}
       C_V\simeq B_V\Lten_A k,\qquad
       (B_V/\mm B_V)^\vee=D_V^0 .
\end{equation}
In particular $\operatorname{rank}_R B_V=m_V$ without having to identify
the two projectors explicitly. Dualize \eqref{eq:tor}. This gives the
graded identity, including the noninvariant case by Section~\ref{sec:local}.
Since tempered representations of $\GL_n$ are generic,
\cite[\paper{2008.05036v2}{35}{(5.2.1) and Theorem~5.2.2}]{BP} gives
\[
 P_{\pi,V}(t)=
 \begin{cases}
   2^{r-1}(1+t)^s & r>0,\\
   (1+t)^s & r=0,\ V\text{ split},\\
   0 & r=0,\ V\text{ nonsplit}.
 \end{cases}
\]
Here $r=0$ forces even dimension. The total formula already follows
from the spectral rank in Proposition~\ref{prop:coarse}. In particular
all homology spaces in \eqref{eq:bridge} are finite dimensional and
vanish outside a finite range. Hence biduality over $k$ gives the
comparison in Section~\ref{sec:main}.
\end{proof}

\section{The Yoneda action and quadratic twisting}

\subsection{Normal directions and self-extensions}\label{sec:yoneda}

There is an intrinsic version of Theorem~\ref{thm:main}. Write $G_n=\GL_n(E)$
and, in the conjugation-invariant case, set
\[
 \sE_\pi=\Ext^1_{G_n}(\pi,\pi),\qquad
 \sE_\pi^\pm=\{v\in\sE_\pi\mid c(v)=\pm v\}.
\]
Here $c$ acts entrywise on $G_n$. An intertwiner $\pi^c\simeq\pi$
identifies the two ends of an extension. Its scalar ambiguity cancels,
so this is an involution. The right action on periods is composition,
$\ell\cdot a=\ell[j]\circ a|_{H_V}$ for $a$ of degree $j$.

\begin{theorem}[Yoneda form]\label{thm:yoneda}
Under the hypotheses of Theorem~\ref{thm:main} with $\phi^c\simeq\phi$,
the positive eigenspace $\sE_\pi^+$ acts by zero, and $\dim\sE_\pi^-=s$.
For every $V$ the Yoneda map is an isomorphism
\begin{equation}\label{eq:yoneda}
   D_V^0\otimes_k\bigwedge\nolimits^i\sE_\pi^-
       \longrightarrow D_V^i,\qquad
       \ell\otimes v_1\wedge\cdots\wedge v_i
              \longmapsto\ell\cdot v_1\cdots v_i .
\end{equation}
\end{theorem}

\begin{proof}
First consider the absolute self-pairing. The argument for
Lemma~\ref{lem:positive} without the dualizing line gives a
\emph{nonnegative} weight bound for $L(0,C)^*\sS_\pi$.
Indeed the first term $-\wt\det W_d$ drops out of \eqref{eq:bound}
and the bound after flag cohomology is $\alpha(W_d)\ge0$.
Consequently
\[
      \sS_\pi\otimes^{\mathbf L}\DD\sS_\pi
\]
has strictly positive derived-fibre weights on every boundary orbit.
It is bounded above with coherent cohomology and is equivariant for
the auxiliary dilation. The proof of Proposition~\ref{prop:local}
applies to this source with the identity in place of $f$.
By biduality,
\[
 \RHom(\sS_\pi,\sS_\pi)
     \simeq\RHom(\sS_\pi\otimes^{\mathbf L}\DD\sS_\pi,\omega).
\]
Thus restriction to the open orbit is an isomorphism on self-Ext.
Being restriction, it respects composition.

By exact invariants $\mathrm R\chi_*\sO=\sO$.
Hence $L\chi^*$ is fully faithful on perfect complexes on the quotient
base, by the projection formula. The residue field is perfect there.
Lemma~\ref{lem:nil} and the fully faithful neutral embedding give
\begin{equation}\label{eq:self}
  \Ext^\bullet_{G_n}(\pi,\pi)
     \simeq \Ext_A^\bullet(k,k)
     \simeq \bigwedge\nolimits^\bullet T_\phi Y_E .
\end{equation}
The last isomorphism is the Koszul calculation, with products represented
by successive contractions. This calculation of the self-pairing is
independent of (R).

We identify the involution in \eqref{eq:self} without assuming any
Galois equivariance of the categorical equivalence. A self-extension
defines a tangent vector to the Bernstein centre. For a central function
$z$, the endomorphism $z-z(\lambda)$ on the middle term factors from
the quotient copy of $\pi$ to the subobject copy of $\pi$ by a scalar.
These scalars define a derivation, functorial under field conjugation.

By centre linearity and restriction to the open orbit this derivation is
the differential of the map which lists all Weil letters of the blocks.
It is injective on $T_\phi Y_E$. To see this on a chain, let $P_a$
be the monic root polynomial of the multiplicity variables for the
strings of length $a$, and let $Q_x$ be that for the vertex $x\ge0$,
using the same local twist coordinates. Then
\[
            Q_x=\prod_{a:\ x\in J_a}P_a,\qquad
            P_{2x+1}=Q_x/Q_{x+1}.
\]
For the last vertex put $Q_{x+1}=1$. Monic division recovers the
coefficients by regular functions, even at a repeated root.
The listing of letters commutes with $c$ by ordinary local Langlands.
The injective differential therefore identifies the action of $c$ on
$\sE_\pi$ with the permutation of the two sets of exchanged variables.
It follows that
\[
 \sE_\pi^+=T_\phi(Y_E^c),\qquad
 \sE_\pi^-\xrightarrow{\sim}N_\phi,\qquad
 \dim\sE_\pi^+=r+s,\qquad \dim\sE_\pi^-=s .
\]

It remains to identify the action. The comparison \eqref{eq:bridge}
is natural in maps of the test, including shifts. On the open orbit
the pairing is tensoring by $\sS_\pi$, naturally in that object.
By \eqref{eq:invariants} the action on $C_V$ is therefore the action
of $\RHom_A(k,k)$ on $B_V\Lten_A k$ through the last factor.
Choose regular coordinates $z_1,\ldots,z_{r+s}$ along $Y_E^c$ and
$u_1,\ldots,u_s$ generating $I$. In the residue Koszul resolution,
a tangent vector acts by contraction on its degree $-1$ generators.
After tensoring with $B_V$, the $z$-complex resolves $B_V/\mm B_V$
by freeness over $R$, while the $u$-differential is zero. The induced
contraction thus depends only on the normal component of the vector.

Dualizing on cohomology gives precisely right composition on the
periods. In dual bases, the iterated contractions of the $u$-generators
pair the exterior bases by determinants. They are alternating and give
an isomorphism in every degree. This proves \eqref{eq:yoneda}.
\end{proof}

\begin{remark}
One may state the refinement using only restriction and Yoneda
composition. For invariant tempered $\pi$, its periods are generated
by ordinary invariant forms under the anti-invariant self-extensions,
freely over their exterior algebra. The invariant self-extensions act
trivially. This formulation makes sense before choosing any categorical
equivalence.
\end{remark}

\subsection{An equivariant refinement}\label{sec:equiv}

Let $\iota$ denote twisting an $F$-lift by $\eta_{E/F}$. Since its
restriction to $W_E$ is trivial, this gives an involution over $\PP_E$
and hence an operator on $f_*\omega_{\PP_F}$. In the coarse model use
the induced action on functions. In the coordinates of the proof,
twisting permutes the two colours, or preserves the induced label.
There is no determinant sign from the dualizing complex. On the open
charts the adjoint and group determinants cancel equivariantly.

\begin{proposition}\label{prop:sign}
Suppose $\phi^c\simeq\phi$. On $\Tor_i^A(B,k)$ the trace of $\iota$ is
zero for $r>0$ and is $\binom si$ for $r=0$.
\end{proposition}

\begin{proof}
The action fixes $A$ and the exterior factor in \eqref{eq:tor}.
For a fixed block of multiplicity $m>0$ it sends a choice of roots
of size $a$ to its complement of size $m-a$. On the locus of distinct
roots this permutation has no fixed point, even for $2a=m$.
The trace is regular over the base because the whole module is finite
free. Its vanishing there implies its vanishing at the repeated root.
On exchanged pairs the induction is unchanged by quadratic twist,
and the action on the single diagonal ring is the identity.
Take the tensor product over the orbits.
\end{proof}

Choose the base Hermitian space defining $H$ as $V^+$, split for even $n$.
Let $\kappa$ act on $\sP_X^{\nrm}$ as $+1$ on the contribution of
the neutral component of $\Bun_H$ and as $-1$ on the other.
It is natural to ask for a normalized comparison satisfying
\begin{equation}\label{eq:refinement}
       \big(\cat_\psi(\sP_X^{\nrm}),\cat_\psi(\kappa)\big)
           \ \simeq\ \big(f_*^{\ICoh}\omega_{\PP_F},\iota\big).
\end{equation}
Under \eqref{eq:refinement}, the individual formula would follow directly
by taking the two eigenspaces, including in degree zero. There is a
geometric reason for the candidate involution. In coordinates with dual
subgroup embedded diagonally in $\GL_n\times\GL_n$, the class of
$(-1,1)$ normalizes that subgroup and is fixed modulo it under swapping the
two factors. The resulting cocycle on the subgroup is $(-1,-1)$ on the
nontrivial coset. This is quadratic twisting.

The ranks from \cite{BP} and Proposition~\ref{prop:sign} show that the
two involutions are conjugate on the completed $R$-module $B$, since their
eigensummands are free of matching ranks. This gives no preferred
conjugacy on the stack. Equation \eqref{eq:refinement} remains a separate
question.

\begin{remark}
In \cite[\paper{2601.02258v1}{54}{Proposition~6.31}]{TL} the numerical calculation uses
supercuspidal hypotheses. The warning in \cite[\paper{2601.02258v1}{51}{Remark~6.24}]{TL}
is relevant even for a discrete series. Here the test is the
neutral extension of the representation. The grading arises from
derived restriction, with trivial shearing of the relative dual space.
Centring enters both \eqref{eq:centres} and the identification of the
open flags. A nontrivial Arthur factor can move a segment off centre.
The localization proof gives no such reduction in that setting.
\end{remark}

\section{Variants of the comparison}

\subsection{Parameters with trivial Deligne factor}\label{sec:zero}

Assume every summand of $\phi$ has length one. Its unitary Weil labels
can repeat and can be ramified. Then the arrows of Section~\ref{sec:chart}
are absent, and that chart is smooth. Its coarse local base is already
$Y_E$. There is no smaller monodromy orbit to remove.

\begin{corollary}\label{cor:zero}
In this case Theorems~\ref{thm:main} and \ref{thm:yoneda} require only
\textup{(R)} and the absolute equivalence in its centre-linear,
Whittaker and duality normalization. No parabolic comparison is needed.
\end{corollary}

\begin{proof}
Let $Z_{\mathfrak s}$ be the Bernstein centre of the block and
$W_{\mathfrak s}$ its Whittaker projective. Consider
\[
       U=W_{\mathfrak s}\Lten_{Z_{\mathfrak s}} k_\lambda .
\]
The residue field is perfect over this smooth centre, so $U$ is built
by a finite projective complex from $W_{\mathfrak s}$. Its image under
$\cat i_!$ is the derived central fibre of the structure sheaf. This
uses only the Whittaker condition
$\cat i_!W_{\mathfrak s}=\sO_{\PP_{E,\mathfrak s}}$
and centre linearity. In the chart the fibre is $L\chi^*k$, an ordinary
sheaf by the elementary Koszul computation of Section~\ref{sec:springer}.
It has no negative self-Ext and its endomorphism ring is $k$ by
exact invariants. These properties pass to $U$ by full faithfulness.

The cohomology modules of $U$ have finite length and all their simple
factors are $\pi$. Indeed the type algebra is finite over the Bernstein
centre, the central ideal kills cohomology, and a given supercuspidal
support of unitary letters has just one irreducible subquotient.
Their normalized product is irreducible, also for repeated letters.
Moreover $H^0(U)\ne0$, since the generic representation $\pi$ is a
quotient of $W_{\mathfrak s}$.

If the extreme nonzero degrees were $a<b$, there would be a nonzero
map $H^b(U)\to\pi\to H^a(U)$, using a simple quotient and a simple
submodule. Composing with the two truncation maps would give
$U\to U[a-b]$ nonzero on degree $b$, a contradiction. Thus $U$ is
concentrated in degree zero. If its length exceeded one, the same
construction would give a nonscalar endomorphism. Hence $U\simeq\pi$.

We have proved $\sS_\pi=L\chi^*k$ directly. Apply
\eqref{eq:bridge}, \eqref{eq:invariants} and the argument of
Section~\ref{sec:yoneda}. In the noninvariant case the restriction fibre
is empty as before.
\end{proof}

The short argument explains a distinction between the two
notions of fibre. For a repeated label of multiplicity $m$, the
matrix part of the central fibre is the entire nilpotent cone in
$\mathfrak{gl}_m$. The residual gerbe of the semisimple point alone
would set the matrix equal to zero. This distinction persists even when
the Weil--Deligne monodromy vanishes.

\subsection{Recovering the test from relative kernels}\label{sec:kernel}

A second route to the categorical inputs specifies which
\emph{additional instances} of the normalized period conjecture can do
the work of the parabolic comparison in (A). It does not deduce it
from (R) for $G/H$ alone.

\noindent\textup{(K)} \emph{The kernel hypothesis.}
For groups $J$ of general linear type over $E$, regarded by restriction
of scalars over $F$, take Whittaker-normalized absolute equivalences,
compatible with the usual Bernstein centres and external products on
compact objects. Here Whittaker normalization includes
$\cat_J(i_!W_{\psi,\mathfrak s})=\sO_{\PP_{J,\mathfrak s}}$ for each
block, where $W_{\psi,\mathfrak s}$ is its Whittaker projective.
Use compatible choices of Haar lines and exterior products for
Bernstein--Zelevinsky duality. All Whittaker data in each such group
are conjugate.

Let $P=MU_P\subset J$ be a standard parabolic. For $J\times M$
assume \cite[\paper{2601.02258v1}{49}{Conjecture~6.19}]{TL} also for the following pairs, including
$P=J$. The automorphic space is
\[
       Y=J/U_{P^-},\qquad (g,m)\cdot xU_{P^-}=gxm^{-1}U_{P^-}.
\]
It is parabolically induced from $M$ with its left and right actions.
Take the dual induced from the group pair, with the graph of Chevalley
on the second factor, as in \cite[\paper{2601.02258v1}{56}{Definition~6.41}]{TL}.
Denote the automorphic maps from $\Bun_{P^-}$ by $p_-,q_-$ to
$\Bun_J,\Bun_M$, and the spectral maps from $\PP_P$ by $p,q$ to
$\PP_J,\PP_M$. The stabilizers are the graphs of the Levi map
and of the Levi map followed by $\chv$, respectively. Thus the two
kernels to be matched are
\begin{equation}\label{eq:kernels}
 K_{\rm aut}=(p_-,q_-)_!\mathcal I_{P^-},\qquad
 K_{\rm sp}=(p,\chv q)_*^{\ICoh}\omega_{\PP_P},
\end{equation}
where $\mathcal I_{P^-}$ is the square root of the dualizing complex
used for normalized Eisenstein series. Indeed the group fibre has an
invariant volume form and the remaining factor is the one for $J/P^-$.
This is also the calculation of \cite[\paper{2601.02258v1}{56}{Propositions~6.37 and 6.40}]{TL}.

\begin{proposition}\label{prop:kernel}
Under \textup{(K)}, the duality and neutral-object comparisons needed in
\eqref{eq:bridge} and \eqref{eq:flag} hold. Thus Theorem~\ref{thm:main}
also follows from \textup{(R)} and \textup{(K)}, as does Theorem~\ref{thm:yoneda}.
\end{proposition}

\begin{proof}
Take compact tests $A_1$ on $\Bun_J$ and $A_2$ on $\Bun_M$.
The defining property of $\DD_{\rm BZ}$ and the projection formula give
\begin{align*}
 &\RHom(A_1\boxtimes A_2,K_{\rm aut})\\
 &\quad\simeq\RG_c(\Bun_{P^-},p_-^*\DD_{\rm BZ}A_1
                 \otimes q_-^*\DD_{\rm BZ}A_2\otimes\mathcal I_{P^-})\\
 &\quad\simeq\RHom(A_1,\mathrm{Eis}_{P^-!}\DD_{\rm BZ}A_2).
\end{align*}
This identity uses the automorphic kernel itself, so no Eisenstein
compatibility of the equivalences has been assumed.

Put $F_j=\cat(A_j)$ for $j=1,2$ with the group understood. On the
spectral side the corresponding pairing is
\begin{align}
 &\RHom(F_1\boxtimes F_2,K_{\rm sp})\notag\\
 &\quad\simeq
   \RHom_{\PP_P}(Lp^*F_1\otimes^{\mathbf L}Lq^*\chv^*F_2,\omega_{\PP_P})
       \notag\\
 &\quad\simeq
   \RHom_{\PP_J}(F_1,\Rp_*Lq^*(\chv^*\DD F_2)).                 \label{eq:kerpair}
\end{align}
Here $\PP_P$ is derived. By \cite[\paper{2606.00983v2}{141}{Theorem~3.3.1} and
\paper{2606.00983v2}{145}{Lemma~3.5.3}]{HM},
$p$ is schematic proper and $q$ is a local complete intersection
with trivial relative dualizing complex. The map into the product is schematic. It factors as the graph of
$\chv q$ (affine by the affine diagonal) and a base change of $p$. Work on the components meeting the
compact tests. The kernel is bounded below, so the first adjunction
is computed in $\QCoh$. For the second line of adjunction use
\[
 \rsh_{\PP_P}(Lq^*D,\omega_{\PP_P})
          \simeq Lq^*\rsh_{\PP_M}(D,\omega_{\PP_M}),\qquad D\in\Coh(\PP_M).
\]
This identity can be checked on charts by a bounded-above finite-rank
resolution of $D$ and the finite Tor amplitude of $q$. It does not
require $Lp^*F_1$ to be bounded.

By external product compatibility and the kernel hypothesis the two
pairings agree naturally in both compact tests. The restricted Yoneda
embedding for a compactly generated category detects the resulting
objects, so we have
\[
 \cat_J\big(\mathrm{Eis}_{P^-!}\DD_{\rm BZ} A_2\big)
       \simeq \Rp_*Lq^*(\chv^*\DD\cat_M(A_2)).
\]
Taking $J=M=P$ first gives the required twisted duality. Applying this
case to $M$ and replacing $A_2$ by $\DD_{\rm BZ} A_2$ then gives
\begin{equation}\label{eq:eis}
     \cat_J(\mathrm{Eis}_{P^-!} A_2)
          \simeq \Rp_*Lq^*\cat_M(A_2).
\end{equation}
On the neutral stratum
$\mathrm{Eis}_{P^-!} i_{M!}= i_{J!}\operatorname{Ind}_{P^-}^{J,\nrm}$
by \cite[\paper{2409.07363v1}{12}{Corollary~2.2.1(1)}]{HHS}.

Finally, in the single-label block of Lemma~\ref{lem:single}, use the
Levi with one supercuspidal letter per factor. Its supercuspidal block
generator is the corresponding Whittaker projective and its normalized
induction is the required compact projective generator
\cite[\paper{2606.00983v2}{223}{Section~7.2, pp.~222--223}]{HM}. By (K) and \eqref{eq:eis} this generator
goes to the coherent Springer object. This is all the generator information
in Lemma~\ref{lem:single}. A second application of \eqref{eq:eis}, this
time with one discrete series per factor, gives Lemma~\ref{lem:inc}.
The proof uses only the image of the chosen generator and
\eqref{eq:eis}.
\end{proof}

\subsection{Hypotheses and specializations}\label{sec:sources}

There are three levels of assertion in this note.
\begin{enumerate}
\item The calculation of $B\Lten_A k$ in Proposition~\ref{prop:coarse}
uses only quadratic restriction and the local symmetric powers.
In particular its Euler characteristic is $2^r$ for $s=0$ and zero
for $s>0$. Its length in degree zero is $2^r$ in either case.
\item For the specified derived flag object, Lemma~\ref{lem:positive},
Proposition~\ref{prop:local} and Lemma~\ref{lem:nil} give the spectral
calculation of Proposition~\ref{prop:spectral}. The same localization
computes the self-pairing in Section~\ref{sec:yoneda}.
\item Conditions (R) and (A), or (R) and (K), identify this calculation with the smooth
period. Only the explicit evaluation of the two separate ranks uses
the ordinary multiplicity theorem. Equation \eqref{eq:refinement} is
not assumed in Theorem~\ref{thm:main}. The companion note \emph{Yoneda Products and
Tempered Unitary Periods} treats the smooth statement separately.
\end{enumerate}
For invariant $\phi$ the two useful specializations of the
total polynomial are therefore
\[
 P_\pi(0)=2^r,\qquad
 \frac{1}{s!}P_\pi^{(s)}(-1)=2^r,\qquad
 P_\pi(t)=\sum_{[V]}P_{\pi,V}(t).
\]

\section*{Declaration of generative AI use}

This paper is generated by ChatGPT Astra 6.3 to categorify a graded version of the Prasad conjecture.

\end{document}